\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,top=25mm,bottom=26mm,left=29mm,right=29mm,footskip=30pt]{geometry}
\usepackage{booktabs,array,microtype,titlesec}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Adam Henriksson},
pdftitle={Ordinal sums and the equality case of the 1/3\textendash 2/3 conjecture}}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection.}{.45em}{}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\section}{0pt}{11pt plus 2pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt plus 1pt minus 1pt}{.55em}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pre}{\prec_f}
\newcommand{\blk}{\mathcal B}
\newcommand{\HH}{\cite{prefix}}

\begin{document}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt}
\newcommand{\bal}{\beta}
\newcommand{\Lam}{\lambda}
\newcommand{\cT}{\mathcal T}
\newcommand{\posi}[1]{(#1)_+}
\newcommand{\ex}{\mathrm e}
\newcommand{\tight}{q_{\ast}}
\newcommand{\switch}{q_0}
\begingroup\centering
{\fontsize{17}{21}\selectfont\bfseries
Ordinal sums and the equality case\\of the \mbox{1/3--2/3} conjecture\par}
\vspace{8pt}
{\large Adam Henriksson\par}
\vspace{3pt}
{\small First draft 16 December 2026\quad Revised 22 December 2026\par}
\endgroup
\vspace{5pt}
\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}
\setlength{\topsep}{3pt}\setlength{\parsep}{0pt}}
\item[]\small\textbf{Abstract.}
Let $F$ be the disjoint union of a two-point chain and a singleton.
A finite nonchain has balance constant at most $1/3$ precisely when it
is an ordinal sum of singletons and copies of $F$. When just one point
has the first minimum as its sole predecessor, the insertion argument
reduces the problem to two initial runs and $2\,873$ integer certificates. Under a condition on three-element antichains we give a
direct proof without rank estimates. In width two we show that Ye's
sharp gap above $1/3$ is unchanged if one compares only consecutive
points in order of mean rank. We present a computer-assisted proof
of this last result, verified in Lean~4. We also determine the least
possible separation of the means over a range of comparison
probabilities. The results have not been independently reviewed.
\end{list}

\section{The equality case}

Choose a linear extension $f$ of a finite poset $P$ uniformly at random.
Write $x\pre y$ if $f(x)<f(y)$, with ranks starting at one. Put
\[
  p(x,y)=\PP(x\pre y),\qquad \bal(x,y)=\min\{p(x,y),p(y,x)\},\qquad
  \delta(P)=\max_{x\ne y}\bal(x,y).
\]
We take an empty maximum to be zero. The $1/3$--$2/3$
conjecture~\cite{kislitsyn} asserts that $\delta(P)\ge 1/3$ whenever
$P$ is not a chain. Which posets give equality?

Write $F$ on the points $x,y,z$, with $x<_{F}z$ its only strict
comparison. There are just three extensions,
\[
                 yxz,\qquad xyz,\qquad xzy .
\]
Each incomparable pair has balance $1/3$. In an ordinal sum every
point of an earlier summand is below every point of a later one.
The choice of a uniform extension amounts to choosing independent
uniform extensions of the summands and concatenating them. Thus one
can repeat $F$ and insert singletons anywhere between copies without
changing the balance constant. Denote by $\blk$ the class of all such
ordinal sums, including the chains.

\begin{thm}\label{main}
For every finite nonchain $P$,
\[
  \delta(P)\le\tfrac13\quad\Longleftrightarrow\quad
  \delta(P)=\tfrac13\quad\Longleftrightarrow\quad P\in\blk .
\]
In each case $P$ has width two.
\end{thm}

Aigner~\cite{aigner} proved the characterization in width two.
See Bai and Chan~\cite[\S1.6]{bai} for the general question.
Sah~\cite[Conjecture~5.2]{sah} asked for a uniform gap above $1/3$
outside $\blk$. Aguilera~\cite{aguilera} proved such a gap. The
21 December version~\cite{previous} deduced Theorem~\ref{main} from it.

Here we return to the proof of the first draft~\cite{first}.
The three lists for $F$ suggest what to count in a larger poset.
When the first minimum is the sole predecessor of just one point, we
obtain three possible starts of equal probability. Delete the three
points and fix an extension of the remaining order. The number of ways
of putting the points back depends on two runs at the beginning of
that extension. Proving that both runs are empty gives the required
first summand.

The first draft assumed the early rank estimates and the exclusion of
several children at equality. Section~\ref{early} specifies the estimates
we use from the early-prefix argument~\HH, following a strategy of
Swee Hong Chan. Appendix~\ref{endpoint} treats the case of several
children at the weak bound. For one child we use the same integer
multipliers as in the first draft. Section~\ref{direct} gives a short
proof under a condition on antichains that dispenses with both the
early estimates and the finite calculation.

There is a second question suggested by $F$. Its mean ranks are
$4/3,2,8/3$, so the two pairs attaining $1/3$ are consecutive in order
of mean rank. Does requiring the pair to be consecutive change the
best bound? Sections~\ref{tests} and~\ref{neighbors} answer this in
width two. We then ask how accurately one has to know the means to
put a pair in its more probable order. At probability $1/3$ the answer
comes from the same example, since the two gaps in $F$ are both $2/3$.

\section{Mean ranks and deletion}\label{early}

We use $i<j$ for the order of the labels and $i<_{P}j$ for the partial
order. Number the points in increasing order of $h_i=\EE f(i)$. Denote by
$D_i$ the set of strict predecessors of $i$, and put
\[
  d_i=\sum_{j\in D_i}2^{j-1},\qquad
  T_i=\max_{j\in D_i} f(j),\qquad M_i=\EE T_i,\qquad w_i=h_i-M_i,
\]
with $\max\varnothing=0$. We call $d_i$ the mask of $i$. For example, mask
$5$ means that the strict predecessors are precisely $1$ and $3$.
The first $n$ labels form an ideal, which we denote by $[n]$. The first
$n$ entries in an extension need not be these labels.

Under the weak balance bound one can also label the points by
majorities. Direct $x$ towards $y$ when $p(x,y)\ge2/3$. A directed
triangle would have at least two of its three arrows respected on
average, and no list respects all three. Thus every extension would
respect exactly two arrows and each probability would equal $2/3$.
The three points would be incomparable in pairs, so one could list
them in an order respecting only one arrow. Indeed any order on an
antichain extends to a linear extension, by listing the remaining
predecessors of each successive point first. This contradiction proves
transitivity. The majority order is a linear extension.

\subsection{Rank estimates}
For the forward implication assume
$\delta(P)\le 1/3$. We use the following results of~\HH. The mean ranks
are distinct and $p(j,i)\le1/3$ for $i<j$. With
\[
 D=1.688,\qquad a=0.44,\qquad b=0.0938,\qquad
 L(r)=\max\{0.6666r,\,0.70r-0.072\}
\]
we have
\begin{align}
  |h_i-i|&\le D,\qquad h_j-h_i\ge L(j-i) \quad (j\ge i),\label{span}\\
  h_{i+1}-h_i&\ge a+b\max(w_i,w_{i+1}). \label{adj}
\end{align}
See~\cite[Lemma A.6.1, Proposition A.7.1, Theorems B.1.2 and B.8.1, and
\S3]{prefix}. For the second part of~\eqref{span}, group steps in threes.
Each group gives at least $2.1$ and each remaining step at least $0.6666$.
If $x<y$ are incomparable, $D_y\ne\varnothing$ and
$B=\PP(f(x)<T_y)\le 1/3$, we use the following estimate
from~\cite[\S8.1, (18)]{prefix}.
\begin{equation}\label{del}
 h_y\ \ge\ h_x+\tfrac13+C(B)(h_x-M_y+B),\qquad
 C(B)=\frac{1-3B}{4-3B}.
\end{equation}
The probability bounds needed for~\eqref{del} are $p(y,x)\le1/3$ and $B\le1/3$.
We give a proof of~\eqref{del} in Appendix~\ref{gapapp}.

\begin{prop}\label{opening}
Suppose $\delta(P)\le1/3$ and $P$ has at least two minimal points.
Its minima are $1$ and $2$. The unique point with strict predecessor set
$\{1\}$ is $3$.
\end{prop}
The first assertion and $D_3=\{1\}$ follow from the first part of
\cite[Theorem B.1.1]{prefix}. Its assertion about a second such point
assumes $\delta(P)<1/3$. We do not apply that assertion. In
Appendix~\ref{endpoint} we prove that the argument excluding two or more
such points works also at equality.

\subsection{Deleting an ideal}
Let $e(Q)$ be the number of linear extensions of $Q$ and
$\operatorname{Min}(Q)$ its set of minimal points. Write $H_Q(A)$ for the expected
first rank of a member of $A$ in a uniform extension of $Q$, with value
$|Q|+1$ for the empty set. Write $r_Q(i)$ for the probability of starting
with $i$, and put $r_Q(i)=0$ for a nonminimal point. Here is an
elementary proof of the deletion inequalities used in~\HH.

\begin{lemma}\label{deletion}
If $I$ is an ideal of $Q$, $A\subseteq Q\setminus I$ and $i\notin I$, then
\[
 H_{Q\setminus I}(A)\le H_Q(A),\qquad
 r_{Q\setminus I}(i)\ge r_Q(i).
\]
\end{lemma}
\begin{proof}
It suffices to remove one minimum $u$. Put $R=Q-u$ and argue by induction
on $|Q|$, the empty order being immediate. If $i\ne u$ is minimal in $Q$,
let $S_i$ be the set of its strict successors. Inserting $i$ into a list of
$Q-i$ gives as many slots as the first rank of $S_i$. Thus
\[
 r_Q(i)=\frac{e(Q-i)}{e(Q)}=\frac1{H_{Q-i}(S_i)}.
\]
Use the induction hypothesis to delete $u$ from $Q-i$. This proves
$r_R(i)\ge r_Q(i)$, also true for a new minimum of $R$.

Condition now on the first point. If it is $i\ne u$ outside $A$, remove
$u$ from $Q-i$ by induction. This gives
\[
 H_Q(A)\ge 1+r_Q(u)H_R(A)+
 \sum_{i\in\operatorname{Min}(R)\setminus A}r_Q(i)H_{R-i}(A).
\]
For $R$ nonempty the corresponding equality for $H_R(A)$ has no middle
term and has $r_R(i)$ in the sum. The differences $r_R(i)-r_Q(i)$ over
all minima of $R$ sum to $r_Q(u)$, and each $H_{R-i}(A)$ in the sum is
at most $H_R(A)$ by induction. Subtraction proves the claim. If $R$ is
empty it is immediate.
\end{proof}

After erasing one point $i$ from a uniform extension, its position,
conditional on the remaining list, is uniform on the legal slots. Averaging
the end ranks gives
\begin{equation}\label{slots}
 2h_i=M_i+\EE\min_{i<_{P}j} f(j),
\end{equation}
with empty minimum $|P|+1$. If $i$ is minimal in $Q$ the slots start at
one. Under the law obtained by erasure, their number $K$ satisfies
$\EE K=2h_i^Q-1$ and $\EE(1/K)=r_Q(i)$, where $h_i^Q$ denotes mean
rank in $Q$. Consequently
\begin{equation}\label{jensen}
 r_Q(i)\ge \frac1{2h_i^Q-1}.
\end{equation}
The law after erasure generally differs from the uniform law on $Q-i$.

We shall also use the following consequence of Lemma~\ref{deletion}.
If $R$ is an upper set and every member has at least $k$ predecessors
in $Q$, then
\[
                        k+h_u^R\le h_u^Q\qquad(u\in R).
\]
Indeed, condition on the first $k$ entries, all of which lie outside
$R$. The remaining list is uniform on the order left by this prefix.
Deleting the rest of $Q\setminus R$ can only decrease the expected
first rank of the singleton $\{u\}$.

\section{The initial three points}\label{runs}

Suppose there is no least point. We may append a chain of any required
length above $P$ so that all subsequent labels used below exist. This
changes neither the old ranks nor any of their comparison probabilities.
The two minima and the point with mask $1$ are original points, since
every added point is above both minima.

We use only the following part of Proposition~\ref{opening}. The first
two points in the majority order, $1$ and $2$, are the only minima,
and at most one point has $1$ as its sole strict predecessor. In fact
there must be such a point.
Otherwise the only possible starts are $2$ and $12$, and interchanging
the first two entries would give $p(2,1)\ge1/2$. For the moment write
$3$ for this point, without assuming its majority rank.

The starts $2$, $12$ and $13$ exhaust the
possibilities. A string specifies consecutive entries starting in position
one. The first event puts $2$ before $1$. Interchanging $1$ and $2$ sends
the second event bijectively to the start $21$, contained in the first.
The last event puts $3$ before $2$. Since $2$ is second in the
majority order, $p(3,2)\le1/3$. All three probabilities are at most
$1/3$, so all are $1/3$. In particular $p(2,1)=p(3,2)=1/3$,
and every extension beginning with $2$ begins with $21$. A point with mask $2$ could immediately follow $2$, so
there is none. It follows that every point beyond the first three lies
above $1$ and at least one of $2,3$.

Let $R=P\setminus[3]$. In a uniform extension of $R$, let $U$ count the
entries before the first successor of $3$, and $V$ the entries before the
first successor of $2$, taking the whole list if necessary. Put
\[
 X=\{i:d_i=3\},\qquad Y=\{i:d_i=5\}.
\]
If $U>0$ the first entry belongs to $X$, and if $V>0$ it belongs to $Y$. Conversely these starts give positive runs, so $UV=0$.
For a fixed list of $R$ the starts $12$, $21$ and $13$ admit respectively
$1+U$, $1+U$ and $1+V$ insertions. Equality of their probabilities gives
\begin{equation}\label{tilt}
 \EE_R U=\EE_R V=t,\qquad
 \PP_P(f|_R\in A)=
 \frac{\EE_R[(3+2U+V)\ind_A]}{3(1+t)}
\end{equation}
for any event $A$ concerning the order on $R$. Here $f|_R$ denotes
the list obtained by striking out the labels $1,2,3$ from $f$.

If $t=0$, all minima of $R$ lie above both $2$ and $3$. Hence
$P=F\oplus R$. We shall exclude $t>0$. Assume it from now on, so both
$X$ and $Y$ are nonempty. Put $\rho=t/(1+t)$.

\subsection{Some consequences of insertion}
For $W=U$ or $V$, after any $k$ entries still in the run the expected
remaining length is at most $t$, by Lemma~\ref{deletion} applied to the
set of successors. Taking $k=1$ and then summing over $k\ge1$ gives
\[
 \PP_R(W>0)\ge\rho,\qquad
 \tfrac12\EE_R W(W-1)=\sum_{k\ge1}\EE_R(W-k)_+\le t^2.
\]
Thus $2\rho\le1$ and $t\le1$. Averaging the rank of the point inserted
last in each of the three starts gives
\begin{equation}\label{means}
 h_1=\tfrac43,\quad
 h_2=2+\frac{\EE_R V(V+1)}{6(1+t)}\le2+\tfrac t3,\quad
 h_3=\tfrac83+\frac{\EE_R U(U+1)}{3(1+t)}\le\tfrac83+\tfrac{2t}3 .
\end{equation}
The expected last predecessor ranks for masks $3,5,7$ are respectively
$h_2+1/3$, $h_3$ and $h_2+h_3-5/3$. Indeed the first of $1,2$ has rank
one, and the first of $2,3$ has rank one on the start $21$ and two
otherwise. The counts of slots which leave at least one run entry before
the inserted point give
\begin{equation}\label{marks}
 \PP_P(\exists i\in X:\ i\pre 3)=2\rho/3,\qquad
 \PP_P(\exists i\in Y:\ i\pre 2)=\rho/3.
\end{equation}
In particular any remaining point precedes $3$ with probability at
most $2\rho/3\le1/3$, since the first such point before $3$ must
belong to $X$. Hence $3$ is indeed third in the majority order.
Finally, condition on the first two entries and delete the remaining
member of $[3]$. Lemma~\ref{deletion} gives
\begin{equation}\label{shiftr}
 h_i^R\le h_i-2\qquad(i\in R).
\end{equation}

\subsection{The labels in the two runs}
If $i\in X\cup Y$, use~\eqref{adj} on both sides of $i$ and
\eqref{span} at $i-1,i+1$. Then
\[
  w_i\le (1+D-a)/b<24,\qquad
  h_i<24+10/3,\qquad i\le29 .
\]
In particular a fixed finite set of labels suffices, even if $P$ is large.

\begin{lemma}\label{singleton}
If one of $X,Y$ consists of a single point $u$, then $u$ has smaller
label than every point of the other set. In particular $|X|+|Y|\ge3$.
\end{lemma}
\begin{proof}
Write $r_i=r_R(i)$ and let $v$ be in the other set. All original minima of
$R$ except $u$ stop the run belonging to $u$. As long as that run
continues, these minima remain available. By Lemma~\ref{deletion} the
probability of continuing at the next step is at most $r_u$. We have
$0<r_u<1$ and the list is finite. Comparison with the infinite geometric
series gives
\[
  t<\frac{r_u}{1-r_u},\qquad r_u>\rho,\qquad r_v\le t .
\]
Let $S$ be the first rank of $u,v$ in $R$ and $p$ the probability there
that $u$ precedes $v$. Until either appears, the conditional probability of
taking $u$ next is at least $r_u$. Summing over the possible positions gives
$p\ge r_u\EE_R S$. When $u$ occurs first, condition on the prefix up to
and including $u$. The mean remaining rank of $v$ is at most $h_v^R$.
Thus $h_v^R\le\EE_R S+p h_v^R$ and
\[
  p\ge\frac{r_u h_v^R}{1+r_u h_v^R}>\tfrac13,
  \qquad h_v^R\ge\frac{1+1/r_v}2\ge\frac{1+1/t}2
\]
by~\eqref{jensen}. A positive run belonging to $u$ begins with $u$,
so in~\eqref{tilt} it contributes at least $t$ to the numerator for
the event $u\pre v$. Hence
$\PP_P(u\pre v)\ge(3p+t)/(3+3t)>1/3$. This forces $u<v$.
If both sets were singletons the two conclusions would be incompatible.
\end{proof}

\subsection{An argument without rank estimates}\label{direct}
Call $S$ a final ordinal summand of $P$ if every point outside $S$ is
below every point in $S$. We allow $S=P$.

\begin{thm}\label{antichain}
Suppose that in every final ordinal summand $S$, each member of each
three-element antichain in $S$ has at least two distinct strict
predecessors in $S$. If $P$ is a nonchain with $\delta(P)\le1/3$, then $P\in\blk$,
$\delta(P)=1/3$ and $P$ has width two.
\end{thm}

The condition is automatic in width two. For an example of width three
take $a<c<x$, $b<y,z$ and $c<y,z$, with no further relations except
those forced by transitivity. The only three-element antichain is
$\{x,y,z\}$. The incomparability graph is connected, so there is no
proper nonempty final ordinal summand.

\begin{proof}
Assume $\delta(P)\le1/3$. Split off a least point if there is one.
Otherwise choose two minima $x,y$, named so that $p(y,x)\le1/3$.
The points incomparable with $y$ form a chain, since $y$ has no
predecessors. Its first point is $x$. Until $y$ occurs the extension
must read off an initial segment of this chain.

Put $C_j=\PP(f(y)\le j)$ and $C_0=0$. The increments of $C_j$ are
nonincreasing, by moving $y$ one position to the left. If the chain
has a $j$th point $u_j$, then $C_j=p(y,u_j)$. Beyond its length
$C_j=1$. Hence no $C_j$ lies strictly between $1/3$ and $2/3$.
If $C_2\le1/3$, all later increments are at most $C_2/2\le1/6$,
which makes it impossible to reach one. On the other hand
$C_2\le2C_1\le2/3$. Thus $C_2=2/3$.

There is a second point $z$ of the chain and $p(z,y)=1/3$.
Its only predecessor is $x$. Every point other than $x,y,z$ is
above $y$ or above $z$. The three starts and~\eqref{tilt} therefore
apply with $x,y,z$ in the roles of $1,2,3$. If $t>0$, both $X$ and
$Y$ are nonempty. The proof of Lemma~\ref{singleton} gives
$p(u,v)>1/3$ in the singleton case before making any use of the labels.
Two singletons would give both strict inequalities for the same pair.
Consequently one set contains two distinct minima of the remainder.
Together with the point they both miss, either $z$ or $y$, they form
a three-element antichain. But $z$ has only one predecessor and $y$
has none. This is a contradiction.

Thus $t=0$ and we may split off $F$. Every final ordinal summand of
the remaining order is one of $P$, so the same argument applies until
nothing remains. The converse and the width assertion follow by
considering each summand separately.
\end{proof}

\subsection{A lower bound on the common mean}
We return to the general case. As before we assume $t>0$ and use the
labels in increasing order of mean rank.

\begin{lemma}\label{small}
The common mean $t$ exceeds $0.07$.
\end{lemma}
\begin{proof}
Suppose $t\le t_0=0.07$ and put
\[
 M=(8+2t_0)/3,\qquad B_0=2t_0/(3+3t_0),\qquad
 g(h,M)=h+a+b(h-M).
\]
For $i\in X\cup Y$ we have $M_i\le M$. If $i\ge19$, then $x=i-1$
is incomparable with $i$. If $f(x)<T_i$, then $x$ occurs before $2$
or $3$, as appropriate, since $x$ is above $1$. The first point of the
corresponding run must already have occurred, possibly at $x$ itself.
By~\eqref{marks} we have $B\le B_0$ in~\eqref{del}. With $A=i-1-D$,
\[
  h_i\ge h=A+\tfrac13+C(B_0)(A-M),\qquad
  i+1+D\ge h_{i+1}\ge g(h,M).
\]
But $g(h,M)-(i+1+D)>0.045$ at $i=19$ and increases with $i$.
Thus every $i\in X\cup Y$ is at most $18$.

Take $z=i+1$. From~\eqref{tilt} and $p(i,z)\ge2/3$ we obtain
$2(1+t)\le3\PP_R(i\pre z)+3t$, using $\pre$ here in $R$. Inserting $i$
into a list of $R-i$ gives at most $f_{R-i}(z)$ positions before $z$.
Since $i$ is minimal in $R$, Lemma~\ref{deletion} and~\eqref{shiftr} give
\[
 \frac{2-t}{3}\le\PP_R(i\pre z)
 \le\frac{e(R-i)}{e(R)}h_z^{R-i}
 \le r_R(i)(i-1+D).
\]
By Lemma~\ref{singleton} at least two points belong to the same set.
Their first probabilities sum to at most $t$. Using the two largest
possible labels gives
\[
 t\ \ge\ \frac{2-t_0}{3}
    \left(\frac1{16+D}+\frac1{17+D}\right)
   =\frac{4387855}{61978752}>0.07,
\]
a contradiction.
\end{proof}

\section{The first eight labels}\label{survival}

\begin{lemma}\label{eight}
At least one label in $[8]$ has mask $3$ or $5$.
\end{lemma}
\begin{proof}
If not, each of $4,\ldots,8$ lies above all of $[3]$. Indeed the first
point above $1,2$ but not $3$ would have mask $3$, and likewise for $5$.
Consider the $r$th of the five points to occur, in the order of the
extension. An $X$ point has already occurred before $3$ with probability
$2\rho/3$. Otherwise, when the last of $[3]$ occurs, no $X$ point has
occurred and every $X$ point is available. Until the first $X$ is chosen
the next entry belongs to $X$ with conditional probability at least $\rho$.
Indeed we have deleted an ideal from $R$ and can use
Lemma~\ref{deletion}. The conditional statement is applied to each actual
prefix ending with the last point of $[3]$.

Consequently the probability that no $X$ precedes the $r$th of the five
points is at most $(1-2\rho/3)(1-\rho)^r$. For $Y$ the bound is
$(1-\rho/3)(1-\rho)^r$. Counting the first point of each kind, if present,
bounds the expected rank of the $r$th point from below by
$5+r-(2-\rho)(1-\rho)^r$. The sum of the five ranks is
$\sum_{i=4}^8 f(i)$ in every list. By~\eqref{span},
\begin{equation}\label{surv}
 h_8\ge H(\rho):=\frac15\sum_{r=1}^5
   \bigl(5+r-(2-\rho)(1-\rho)^r+L(5-r)\bigr).
\end{equation}

By Lemma~\ref{singleton}, three distinct labels in $X\cup Y$ must now
lie between $9$ and $29$. We give the rational calculation ruling this out. Fix $l\le t\le u$, set
$M=(8+2u)/3$, and start with $i=8$, $h=H(l/(1+l))$. The meaning of
a pair $(i,h)$ is that $h_i\ge h$, with $i$ the last label considered.
For each candidate next label $j>i$, $j\le29$, put
\[
 x=j-1,\qquad A=\max\{x-D,\,h+L(x-i)\}.
\]
If $8<i<x$, also include $g(h,M)+L(x-i-1)$ in the maximum, using
the first gap separately. Thus $h_x\ge A\ge M$. For the first label take
$B_*=0$, since every earlier label from $4$ on is above $[3]$.
For the second and third take $B_*=2u/(3+3u)$ by~\eqref{marks}. Use
\begin{equation}\label{transition}
 h'=\max\left\{j-D,\ \frac{A+a-bM}{1-b},\
 A+\tfrac13+C(B_*)(A-M)\right\}.
\end{equation}
The three entries bound $h_j$ from below by~\eqref{span},
\eqref{adj} and~\eqref{del}. Discard this choice if
$\Delta=g(h',M)-(j+1+D)>0$. Otherwise retain $(j,h')$. For a given
$j$ it suffices to retain the smallest surviving $h'$, since each
subsequent lower bound is increasing in it.

The table gives the numbers of distinct labels retained after one and two
steps, and a lower bound for $1000\Delta$ at the third step, rounded down.
All endpoints are included.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$100[l,u]$ & $[7,15]$ & $[15,23]$ & $[23,30]$ & $[30,40]$ & $[40,55]$ & $[55,100]$\\
\midrule
First step & 9&9&10&10&10&10\\
Second step & 11&12&10&12&12&13\\
Third step, $1000\Delta$ &389&256&1009&356&192&145\\
\bottomrule
\end{tabular}
\end{center}
These $1\,775$ transitions leave no third label. By Lemma~\ref{small}
and $t\le1$ the intervals exhaust the possibilities.
\end{proof}

\section{Bounds for a later occurrence}\label{late}

Fix a prefix $[n]$ of labels, $6\le n\le10$. Call points outside $[n]$
exterior. For $p=2,3$ write
\[
 I_p=\ind_{\{\text{some exterior point precedes }p\}},\qquad
 J_p=\ind_{\{f(n)<f(p)\}}.
\]
If mask $3$ is absent, any point of $R$ before $3$ is preceded by,
or is itself, a point of $X$, necessarily exterior. It follows that
\begin{equation}\label{mark4}
 \EE I_3=2\rho/3>130/3000 .
\end{equation}
Here we used~\eqref{marks} and Lemma~\ref{small}.

A mask $q=3$ or $5$ must occur later if it is absent from the prefix.
The same is true if it occurs just once in the prefix and a point of the
other mask has smaller label, by Lemma~\ref{singleton}. The next estimate
allows one to use this information without specifying how late the
occurrence is.

\begin{lemma}\label{later}
Suppose that $d_y=q$ for some $y>n$. For the two choices
\[
 (q,p,M,K)=(3,2,8/3,3.410)\quad\text{or}\quad
            (5,3,10/3,3.620)
\]
we have, for $7\le k\le n$,
\begin{equation}\label{latercap}
 h_k\le 0.70k+K+12\,\EE(I_p+J_p).
\end{equation}
\end{lemma}
\begin{proof}
Put $x=y-1$. Then $x$ is incomparable with $y$ and is above $1$.
Thus $B=\PP(f(x)<T_y)=\PP(x\pre p)\le1/3$. According as $x>n$ or $x=n$, the event is
counted by $I_p$ or $J_p$. We prove the stronger bound with $12B$.

If this bound fails, displacement at $k\le10$ gives
$B<d=(3+D-K)/12$. By~\eqref{span},
\[
 h_x\ge A=\max\{x-D,\ 0.70x+K-0.072+12B\}.
\]
Now $M_y\le M$, so~\eqref{del} and the gap following $y$ require
\[
 G(B,x):=(4-3B)\left[
 g\bigl(A+\tfrac13+C(B)(A-M),M\bigr)-x-2-D
 \right]\le0 .
\]
For fixed $B$ this expression decreases up to
$x_0(B)=(K-0.072+D+12B)/0.30$ and increases thereafter. Indeed the
two slopes, divided by $4-3B$, are
$0.70(1+b)(1+C(B))-1<0$ and $(1+b)(1+C(B))-1>0$.

Let $j=\lceil x_0(0)\rceil$ and choose $B_*$ so that $x_0(B_*)=j$.
For $0\le B\le B_*$ the minimum over integers is attained at $j-1$
or $j$. For $B_*\le B\le d$ use the lower bound at the real minimum
$x_0(B)$. On each of these three paths the expression is concave in $B$.
For constant $x=j$ it is affine, for $x=j-1$ the coefficient of $B^2$
is $-72(1+b)$, and for $x=x_0(B)$ it is $120-240(1+b)$.
It suffices to test the endpoints. The last five columns give
$\lfloor1000G\rfloor$ there, in the order
\[
 (0,j-1),\quad (0,j),\quad (B_*,j-1),\quad (B_*,j),\quad(d,x_0(d)).
\]
\begin{center}
\begin{tabular}{@{}cccrrrrr@{}}
\toprule
$q$ & $j$ & $B_*$ & 1 & 2 & 3 & 4 & 5\\
\midrule
3 & 17 & $37/6000$ & 57 & 290 & 278 & 97 & 1325\\
5 & 18 & $41/3000$ & 54 & 780 & 529 & 335 & 1356\\
\bottomrule
\end{tabular}
\end{center}
All entries are positive, a contradiction.
\end{proof}

\section{The finite calculation}\label{scores}

We give the verification in some detail because bounding the number of
labels says nothing about the number of exterior points. We use a linear
combination of random variables, each with nonpositive expectation.
We call the combination a score. Its conditional mean will be positive
for every fixed order of the exterior points.

\subsection{The list of prefixes}
Start with the three masks $(0,0,1)$. At a word of length $n$, append
in turn the mask of every ideal of the word having mask at least $3$.
These are exactly the allowed predecessor sets after the restrictions
of Section~\ref{runs}. Stop at a word for which a score is supplied or,
at length eight, when neither mask $3$ nor mask $5$ occurs. The latter
case is excluded by Lemma~\ref{eight}. The complete traversal gives
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Number of labels & 6 & 7 & 8 & 9 & 10\\
\midrule
Prefixes with a score & 56 & 378 & 835 & 1322 & 282\\
Excluded by Lemma~\ref{eight} & 0 & 0 & 144 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
No word has to be extended beyond ten. This enumeration uses the labels in order of mean rank.

\subsection{Upper bounds on ranks}
For a word of length $n$ start with
\[
 (C_1,C_2,C_3)=(1.334,2.334,3.334),\qquad C_j=j+D\quad(j\ge4).
\]
Use the upper bounds $m_0=0$, $m_1=1.334$, $m_3=2.667$, $m_5=3.334$,
$m_7=4$ on the expected last predecessor rank of a point with the indicated
mask. These follow from~\eqref{means} and the calculation after it.

Work backwards from $j=n$ to $2$. Lower $C_{j-1}$ to at most
$C_j-0.666$. For each $i\in D_j$ lower $C_i$ to at most $C_j-1$ and,
if $m_{d_i}$ is given, to at most $(C_j+m_{d_i})/2$ rounded up to
thousandths. These operations preserve $h_i\le C_i$ by~\eqref{span}
and~\eqref{slots}, since $j$ is a successor of $i$.

\subsection{Tails}
Each row has an integer $H$, the maximum depth allowed for
the calculation over exterior entries. For $1\le i\le n$ and
$0\le m<n$ we need an upper bound $p_{im}$ on
$\PP(f(i)>H+1+m)$. Put $c=|D_i|$ and $s=H+1+m-c$.
If $s\le0$ or $C_i-c\ge s+1$, use $p_{im}=1$. Otherwise take the
least $z$ in $\{1,\ldots,10000\}/10000$ satisfying
\[
  \sum_{j=0}^s z^j\ge C_i-c
\]
and round $z^s$ up to millionths to obtain $p_{im}$.

To see this, the rank of $i$ has a log-concave mass function by
Stanley's theorem~\cite[Theorem 3.1]{stanley}. Its support is an
interval, since adjacent swaps of incomparable points connect all
extensions. Indeed, move the first point of the desired list to the front
and proceed inductively. The tails $t_j=\PP(f(i)>c+j)$ are log-concave
as well. On the support, the ratio of a tail to its first mass is a sum
of products of successive mass ratios, each nonincreasing as the starting
rank increases. Thus the fraction of a tail removed at the next step
is nondecreasing. As $t_0=1$, for $s>0$ and $t_s>0$ we obtain
\[
 C_i-c\ge\EE(f(i)-c)=\sum_{j\ge0}t_j
 \ \ge\ \sum_{j=0}^s t_s^{j/s}.
\]
It follows that $t_s\le z^s$. The assertion is immediate if $t_s=0$.

\subsection{The rows}\label{coeffs}
A row of \texttt{scores.txt} begins with $n$, a type $q$, the horizon $H$
and the masks $d_1,\ldots,d_n$. The remaining integers are nonnegative
multipliers on the following expressions, in order.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item $f(i)-C_i$ in increasing order of $i$.
\item $\ind_{\{j\pre i\}}-1/3$ for incomparable $i<j$, in increasing
order of $j$, then $i$. Next come the negatives of the expressions for
$(1,2)$ and $(2,3)$. Both have mean zero by the three starts.
\item For type $0$ there is no further term here. For type $4$ use
$130/3000-I_3$ when mask $3$ is absent, by~\eqref{mark4}. For type
$3$ or $5$ use
\[
 f(k)-0.70k-K-12(I_p+J_p),\qquad 7\le k\le n,
\]
in increasing order of $k$, with the parameters of Lemma~\ref{later}.
The row must satisfy one of the two conditions before that lemma.
\item $\ind_{\{f(i)>H+1+m\}}-p_{im}$ in increasing order of $i$ and
then $m$, for the $n^2$ choices above.
\end{enumerate}
Thus each score has nonpositive expectation. The roles of the two
comparisons with mean zero and the use of predecessor masks also occur
in Heilman's stability calculations~\cite{repo}. The rows used here are
those of~\cite{first}.

\subsection{Conditioning on the order of the exterior points}
Fix a linear extension of the exterior. The compatible interleavings
are equiprobable. For its first $k$ points let $G_k$ be the union of
their sets of predecessors in $[n]$. Then
\[
 \varnothing=G_0\subseteq G_1\subseteq\cdots\subseteq[n].
\]
The condition at the $k$th exterior entry is precisely that $G_k$ must
already have appeared. There are no constraints in the opposite direction
because $[n]$ is an ideal. If there is a first exterior entry then $G_1$
contains $\{1,2\}$ or $\{1,3\}$. We allow every nested sequence of ideals
with this property, including repetitions.

Multiply a score by $3\,000\,000$ to make it integral. Write $z$ for
its constant term, $\alpha_i$ for the coefficient of $f(i)$, $\tau_{im}$
for the coefficient of the tail indicator, $\beta_{ij}$ for the coefficient
of $\ind_{\{j\pre i\}}$ and $\epsilon$ for the coefficient of $I_p$.
The term involving $J_p$ has been included in $\beta_{pn}$. Absent
coefficients are zero. If $i$ is last among a named ideal $U$ at rank
$r$, its contribution is
\begin{equation}\label{charge}
 c(U,i,r)=r\alpha_i+
 \sum_{m:\,r>H+1+m}\tau_{im}+\sum_{\substack{j\in U\\j>i}}\beta_{ij}.
\end{equation}
This is nondecreasing in $r$ for fixed $U,i$, even when a comparison
coefficient is negative.

Fix a history $G_1,\ldots,G_k$. For $U\supseteq G_k$ let $N_k(U)$
count strings consisting of the points of $U$ and the first $k$ exterior
entries, respecting all conditions so far. Let $A_k(U)$ sum their scores,
including the constant, the contributions~\eqref{charge} of the points
present, and the exterior indicator if $k>0$. Initialize
$(N_0,A_0)(\varnothing)=(1,z)$. Obtain each other pair by adding the
following contributions, according to the last entry.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item If $k>0$, the last entry can be exterior. Add
\[
 (N_{k-1}(U),\,A_{k-1}(U)+N_{k-1}(U)\epsilon
     \ind_{\{k=1,\ p\notin U\}}).
\]
When there is no mark the added charge is zero.
\item For each maximal $i$ of $U$ outside $G_k$, let $V=U\setminus\{i\}$.
If $i$ is last, add
\[
 (N_k(V),\,A_k(V)+N_k(V)c(U,i,k+|U|)).
\]
\end{itemize}
Each string is counted once. In particular $A_k([n])$ is the total if
the exterior list ends here.

\begin{lemma}[Stopping the calculation]\label{stop}
At each visited history require $A_k([n])>0$. Visit all allowed first
ideals. At depth $k\ge1$ put $L_k([n])=0$ and, for proper ideals $U$,
put
\begin{equation}\label{lower}
 L_k(U)=\min_i\{c(V,i,k+2+|U|)+L_k(V)\},\qquad V=U\cup\{i\},
\end{equation}
where $i\notin U$ and $V$ is an ideal. It suffices to visit the next
ideal $G\supseteq G_k$ only if some $U\supseteq G$ has
\begin{equation}\label{neg}
 A_k(U)+N_k(U)L_k(U)<0.
\end{equation}
If at depth $H$ no such $U$ remains, every finite exterior list gives
strictly positive total score.
\end{lemma}
\begin{proof}
Suppose the next ideal is $G$ and partition interleavings by the set
$U$ present immediately before exterior entry $k+1$. Necessarily
$U\supseteq G$. For a fixed suffix starting with that entry, every
counted string for $U$ can precede the suffix, since the restrictions
on the suffix depend only on $U$ and the exterior history. The mark is
already decided. Keep the order of the remaining named points and put
them consecutively just after entry $k+1$. This can only decrease their
contributions, by~\eqref{charge}. Minimizing over all such orders gives
\eqref{lower}. Thus the sum for that suffix is bounded below by the
left side of~\eqref{neg}.

If the next ideal is skipped, each part of the partition has nonnegative
total. The part $U=[n]$ always occurs and contributes $A_k([n])>0$.
This supplies strict positivity even if some lower bounds are zero.
If the next ideal is visited, compute its totals using all strings again.
Any given finite list either ends at a visited history or has a first
skipped step. This proves the assertion, including the empty exterior.
\end{proof}

\subsection{Verification}
The accompanying \texttt{verify.py} checks the two short tables, the
prefix traversal, the hypotheses on each row and all the rational bounds.
It expands the $2\,873$ rows, which have $19\,719$ nonzero multipliers.
The integer calculation in \texttt{score\_rows.cpp} applies Lemma~\ref{stop}.
It visits $140\,999\,344$ nonempty histories, with maximum depth $30$.
All the strict tests at the full ideal hold and no branch is left open.
Consequently the score has positive expectation conditional on every
exterior order. Its unconditional expectation was nonpositive. This
contradiction proves $t=0$.

\begin{proof}[Proof of Theorem~\ref{main}]
A linear extension of an ordinal sum is a concatenation of extensions of
the summands. In particular the induced order on each summand is
uniform. If a least point exists, split it off. Otherwise
Proposition~\ref{opening} and the conclusion $t=0$ give an initial
summand $F$. This summand belongs to the original poset, so any
appended chain can be discarded. All comparisons on the remaining
summand have the same probabilities as before. Induction, stopping at
a chain or the empty order, gives $P\in\blk$.

Conversely, a nonchain in $\blk$ contains at least one summand $F$.
The three lists of that summand are equiprobable, and comparisons between
summands are deterministic. Hence $\delta(P)=1/3$. Every antichain is
contained in one summand, so the width is two.
\end{proof}

\section{Which comparisons are needed?}\label{tests}

In a nonchain belonging to $\blk$ every incomparable pair has
balance $1/3$. The two incomparable pairs in each copy of $F$ are
neighbors in the order of mean rank. To see which part of this
observation extends to other posets, we first consider an arbitrary
list, and allow the distribution on extensions to vary.

Let $\sigma$ be a linear extension of an $n$-point poset $P$. Write $a\lhd b$ when $a$
is earlier in $\sigma$, and $a<b$ for strict comparison in $P$.
For $a\lhd b$, let $E_{ab}$ be the set of linear extensions placing
$b$ before $a$. Denote by $\cT_\sigma$ the set of pairs $a\lhd b$
such that $a,b$ are incomparable and every point strictly between
them in $\sigma$ is incomparable with both.

\begin{lemma}\label{inside}
For any incomparable $a\lhd b$ there is a pair $(u,v)\in\cT_\sigma$
in the closed interval from $a$ to $b$ with $E_{ab}\subseteq E_{uv}$.
The inclusion is strict if $(a,b)\notin\cT_\sigma$.
\end{lemma}
\begin{proof}
Suppose $a\lhd z\lhd b$. If $a<z$, then $E_{ab}\subseteq E_{zb}$.
Here $z$ and $b$ are incomparable. The inclusion is strict, since an
extension can place $a,b,z$ in that order. To see this, list the ideal
generated by $a$, then the remaining part of the ideal generated by $b$,
then everything else, respecting $P$ in each part. Similarly, if $z<b$,
then $E_{ab}\subsetneq E_{az}$, as witnessed by the order $z,a,b$.
Repeat until neither step is possible.
\end{proof}

A distribution $\mu$ on the linear extensions has \emph{strict majority
order} $\sigma$ if $\mu(E_{ab})<1/2$ whenever $a\lhd b$. In this case
$\mu(E_{ab})$ is the balance of the comparison under $\mu$.
We ask which pairs have to be specified in advance if their exact
probabilities are to decide whether every balance is at most $q$.
The order $P$ and list $\sigma$ are given. The law $\mu$ may vary.

\begin{thm}\label{minimal}
Fix $0<q<1/2$. A set of comparisons decides this question for every
full-support law with strict majority order $\sigma$ if and only if
it contains $\cT_\sigma$. For $1\le w\le n$, the largest possible size
of $\cT_\sigma$ on $n$ points of width at most $w$ is
\[
 (w-1)n-\binom{w}{2}.
\]
\end{thm}

\begin{proof}
Sufficiency follows by taking probabilities in Lemma~\ref{inside}.
For necessity take $(a,b)\in\cT_\sigma$. Write the relevant part of
$\sigma$ as $aMb$, where $M$ is the intervening list. Keeping the rest
fixed, form the four extensions
\[
 u=a b M,\qquad v=M a b,\qquad u'=b a M,\qquad v'=M b a .
\]
They are valid by the definition of $\cT_\sigma$. Each primed word
differs from its unprimed partner only in the comparison of $a,b$.
An inversion common to the two primed words must involve $b$ in
the first and $a$ in the second, so it can only be $(a,b)$.

Let $U$ be the uniform law and $\Delta_l$ the point mass at $l$. Put
\[
 \epsilon=\tfrac14\min(q,1/2-q),\qquad
 c=(q+\epsilon)/2,\qquad
 \nu=\epsilon U+(1-\epsilon-2c)\Delta_\sigma .
\]
Compare $\nu+c(\Delta_u+\Delta_v)$ with
$\nu+c(\Delta_{u'}+\Delta_{v'})$. Both have full support and strict
majority order $\sigma$, since $\epsilon+2c<1/2$. Every comparison
other than $(a,b)$ has the same probability in both laws, with
inversion probability at most $\epsilon+c\le q$. The remaining
inversion has probability at most $\epsilon$ in the first law and at
least $2c>q$ in the second. This proves necessity even if the decision
rule can use all other probabilities jointly.

For a fixed $b$, its earlier partners in $\cT_\sigma$ form an antichain
together with $b$. Indeed, if $a\lhd a'\lhd b$ and $a,a'$ were
comparable in $P$, then $a'$ would rule out $(a,b)$. Hence the number
of pairs is at most $\sum_{i=0}^{n-1}\min(i,w-1)$, as claimed.
On $1,\ldots,n$ take $i<_P j$ exactly when $i+w\le j$, and use
the natural list. A set of $w$ consecutive points is an antichain,
and any $w+1$ points contain a comparable pair. Every pair at list
distance less than $w$ belongs to $\cT_\sigma$, giving equality.
\end{proof}

\section{Consecutive pairs in width two}\label{neighbors}

We return to the uniform law. Write $n=|P|$ and order the points by
increasing mean rank $h_x=\EE f(x)$, breaking ties arbitrarily. This
gives a linear extension $\sigma$. We call two consecutive entries in
a specified list \emph{neighbors}. Put
\[
  N(P,\sigma)=\max_{1\le i<n}\bal(\sigma_i,\sigma_{i+1}),\qquad
  M(P,\sigma)=\max_{(a,b)\in\cT_\sigma}\bal(a,b).
\]
In width two the two maxima are equal. Indeed, a pair in $\cT_\sigma$
and any point between its endpoints would form a three-element
antichain. Comparable neighbors have balance zero.

Correia~\cite{correia} proved the $1/3$ bound for neighbors in width two.
For arbitrary pairs in this width Sah~\cite{sah} obtained a uniform
improvement outside $\blk$, and Ye~\cite{ye} determined the optimal
constant. We show that the same constant works for neighbors. If an
incomparable pair is outside $\cT_\sigma$, Lemma~\ref{inside} gives
a pair in a shorter interval whose reversal is strictly more probable.

\begin{thm}\label{sharp}
Let $P$ have width at most two. If $P\in\blk$, then $N(P,\sigma)$
is zero for a chain and $1/3$ otherwise. If $P\notin\blk$, then
\[
 N(P,\sigma)>\Lam =
 \frac{10999528681-3105\sqrt{433}}{31531330288}
 =0.348842372639\ldots .
\]
No larger constant is possible. Moreover, if $P$ is a nonchain and
$N(P,\sigma)\le 1/\ex$, then $N(P,\sigma)=\delta(P)$ and every pair
attaining $\delta(P)$ consists of neighbors. In fact it suffices that
$N(P,\sigma)<((n-1)/n)^{n-1}$.
\end{thm}

\begin{prop}\label{clip}
Let $P$ be nonempty and let $\sigma$ be in order of mean rank. Put
$c_1=1$ and $c_n=((n-1)/n)^{n-1}$ for $n\ge2$. Then
\[
 \min\{M(P,\sigma),c_n\}=\min\{\delta(P),c_n\}.
\]
If $P$ is a nonchain and $M(P,\sigma)<c_n$, every maximizer of
$\bal$ lies in $\cT_\sigma$. In both statements $n$ may be replaced
by the size of the largest summand in any ordinal sum decomposition.
\end{prop}
\begin{proof}
The case $n=1$ is immediate. A pair whose minority probability is less than $c_n$ has distinct
means in its majority direction. To see the exponent $n-1$, project
the order polytope~\cite{polytope} orthogonally to $\sum z_i=0$. Its
image consists of order-preserving $z$ with $\max z_i-\min z_i\le1$.
Indeed a common translation brings all coordinates into $[0,1]$.
For each extension $f$, the successive differences in its order are
nonnegative and have sum at most one. These $n-1$ differences determine
$z$ uniquely. The resulting simplices have disjoint interiors and equal
volumes by coordinate permutation. In each simplex every successive
difference has mean $1/n$, by symmetry of the barycentric coordinates.
Thus under uniform volume the event $z_y<z_x$ has probability $p(y,x)$
and the mean of $z_y-z_x$ is $(h_y-h_x)/n$.

By Grünbaum's inequality~\cite{grunbaum}, each closed halfspace through
the centroid has at least $c_n>1/\ex$ of the volume. If $h_y\le h_x$,
the halfspace $z_y-z_x\le(h_y-h_x)/n$ lies in $z_y\le z_x$, whence
$p(y,x)\ge c_n$. This proves the assertion.

When $M(P,\sigma)<c_n$, it follows that every comparison in
$\cT_\sigma$ has its less probable order opposite to $\sigma$.
Lemma~\ref{inside} gives the same conclusion for all incomparable pairs
and strictly improves each one outside $\cT_\sigma$. The balance of
a comparable pair is zero. If $M(P,\sigma)\ge c_n$, the displayed
identity follows from $M(P,\sigma)\le\delta(P)$. For an ordinal sum
the uniform law restricts to the uniform law on each summand. Ranks
there change only by a fixed offset. The assertion follows by taking
maxima over the summands, since $c_n$ decreases with $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sharp}]
Since $M(P,\sigma)=N(P,\sigma)$ in width at most two,
Proposition~\ref{clip} gives the assertion about all maximizers.

In an ordinal sum the restrictions of the uniform extension to
the summands are uniform. The computation for $F$ therefore proves
the first assertion. Outside $\blk$ we use Ye's sharp gap
theorem~\cite{ye}, which gives $\delta(P)>\Lam$. Since $\Lam<1/\ex$,
Proposition~\ref{clip} gives $N(P,\sigma)>\Lam$. Ye also gives a
sequence for which $\delta(P)$ tends to $\Lam$ from above. The
inequality $N(P,\sigma)\le\delta(P)$ proves sharpness.
\end{proof}

\subsection{A direct estimate for two chains}\label{lean}
The following proof works also if the list has small errors in its
ordering. We give it because it is the one used in the formal proof.
For $x\ne y$ we shall prove
\[
   p(y,x)\le 7/20\qquad\Longrightarrow\qquad h_y-h_x\ge1/100.
\]
For comparable points this is immediate. Set $D=f(y)-f(x)$ and
$d=\EE D$. In this and the following sections the letters $D$ and
$t$ denote local variables.
Write $P$ as the union of disjoint chains $A,B$. Take an incomparable
pair $x=A_i$, $y=B_j$, with indices starting at one. Put $k=i+j-1$ and
\[
 X=k+1-f(x),\qquad Y=f(y)-k .
\]
Then $X+Y=D+1$, and the events $X\le0$, $Y\le0$ and $D<0$ coincide.
Indeed, exactly one of $x,y$ occurs among the first $k$ points.
The events $X=1$ and $Y=1$ can occur together only when $x,y$ occupy
positions $k,k+1$. Swapping them injects this intersection into $D<0$
for an incomparable pair. Their union is disjoint from $D<0$, so
\begin{equation}\label{mass}
 \PP(X=1)+\PP(Y=1)\le1 .
\end{equation}

\begin{lemma}\label{cdf}
For $Z=X$ or $Y$, $C_j=\PP(Z\le j)$ satisfies
$C_{j-1}C_{j+1}\le C_j^2$ for all integers $j$.
\end{lemma}
\begin{proof}
The rank distribution of each point is log-concave by
Stanley~\cite{stanley}. We give the direct argument for the cumulative
counts used in the formalization.

Encode an extension by the number of $B$-points before each $A$-point.
These numbers are nondecreasing. Their allowed intervals are prescribed
by comparabilities with $B$. Conversely any such profile determines
one extension, by inserting each $A$-point in the indicated slot of $B$,
keeping their order. The same description works after interchanging
the chains, adding a fixed integer to each coordinate, or negating the
profile and reversing the order of its coordinates. In particular $Z$
is one coordinate of such a profile.

Take two profiles $f,g$ with that coordinate at most $j-1$ in $f$ and
equal to $j+1$ in $g$. Superimpose $f$ and $g-1$. At coordinate $i$
let $l_i,u_i$ be the smaller and larger of their two entries. Join
$i<i'$ if $u_i>l_{i'}$. Along every edge, the same profile is strictly
higher at both ends by monotonicity. On the connected component
containing the specified coordinate, exchange $f$ and $g-1$,
then add one back to the second profile everywhere. The new entries
on this component are $g_i-1,f_i+1$, both between the original
$f_i$ and $g_i$. Monotonicity holds across the boundary because there
is no joining edge. The intervals $[l_i,u_i]$ in the shifted picture
are unchanged, so the component and the original profiles can be
recovered. The specified coordinates now equal $j$ and at most $j$,
respectively. This proves
$C_{j-1}(C_{j+1}-C_j)\le(C_j-C_{j-1})C_j$.
\end{proof}

Suppose $0<p=C_0\le7/20$. Put $m=\PP(Z=1)$ and $t=p/m$.
Here $m>0$ by Lemma~\ref{cdf}, since otherwise the positive cumulative
counts could never increase from $p$ to one. The ratios in
Lemma~\ref{cdf} give $C_i\le p(1+1/t)^i$ for all integers $i$, using
the ratio at zero in both directions. Summing below any positive
integer $j$ yields
\[
 \EE Z\ge j-\sum_{i<j}C_i\ge j-pt(1+1/t)^j .
\]
We record the numerical details. For $t\le7/13$ take $j=1$,
giving $\EE Z\ge23/50$. On $[7/13,7/10]$ take $j=2$ for the
same bound. If $m\le1/2$ and $t\le7/10$, then $j=2$ instead gives
$\EE Z\ge2-m(1+t)^2\ge11/20$.
For $t\ge7/10$ the bound $11/20$ always holds. Use $j=2,3,4$ on
the intervals with successive endpoints $7/10,29/20,5/2,4$,
checking both ends by concavity. Thereafter use $j=\lfloor t\rfloor+1$.
For $j\ge5$,
\[
 (1+1/j)^j\le 2+\frac{j-1}{2j}+
 \frac{(j-1)(j-2)}{4j^2}.
\]
This follows from the binomial expansion, since the ratio of
successive terms after the cubic term is at most $1/4$. The resulting
bound $j-(7/20)j(1+1/j)^j\ge11/20$ follows by substitution.
By~\eqref{mass} one of $X,Y$ has the stronger bound, so
$d\ge23/50+11/20-1=1/100$.

\begin{prop}\label{transfer}
Suppose $P$ has width at most two and let $\tau$ be any listing of
its points such that $h_{\tau_i}<h_{\tau_{i+1}}+1/100$ at every step.
Then, for $0\le d_0\le7/20$,
\[
                 N(P,\tau)>d_0\quad\Longleftrightarrow\quad
                 \delta(P)>d_0 .
\]
If $P$ is a nonchain and $N(P,\tau)\le7/20$, every maximizing pair
is consecutive in $\tau$.
\end{prop}
\begin{proof}
Suppose $N(P,\tau)\le d_0$. For any two consecutive entries $x,y$
in that order, $p(x,y)\le d_0$ would imply $h_x\ge h_y+1/100$ by the
estimate just proved, or $h_x\ge h_y+1$ for a comparable pair.
Consequently $p(y,x)\le d_0$ and $h_x<h_y$. Thus $\tau$ is itself
in order of mean rank. Lemma~\ref{inside} gives the bound $d_0$ for
every pair and a strict improvement for every nonconsecutive
incomparable pair. The other implication follows from $N\le\delta$.
Taking $d_0=7/20$ gives the last assertion.
\end{proof}

Since $\Lam<7/20$, Proposition~\ref{transfer} and Ye's theorem also
give the sharp constant for these lists. This includes sorting estimates
with error strictly less than $1/200$ at each point. To obtain larger
allowable errors we now determine how small the difference of two
means can be.

\section{Separation of the mean ranks}\label{diff}

We impose no restriction on the width. The order $F$ shows that
$p(y,x)=1/3$ is consistent with $h_y-h_x=2/3$. We shall see that this
is the smallest possible difference, and that the extremal examples
change as the bound on $p(y,x)$ increases. Put

\[
 G(q)=\inf\{h_y-h_x:\ P\text{ finite},\ x\ne y,\ p(y,x)\le q\}.
\]
The following functions specify both parts of the answer.
Let $a,b,s$ be the positive solutions, respectively, of
\begin{equation}\label{knots}
 q(1+2/a)=1,\qquad
 q(1+2/b+2/b^2)=1,\qquad
 q(1+3/s+2/s^2)=1.
\end{equation}
All three depend on $q$. Put
\[
 F_3(t)=t(1+1/t)^3,\quad
 A(q)=2-\frac{(1+q)^2}{2(1-q)},\quad B(q)=3-q F_3(b).
\]
Let $\switch=0.3611030805\ldots$ be the real root of
$q^3-q^2+3q-1=0$. Let $\tight=0.3648628465\ldots$ be the unique
solution in $[1/3,0.36487]$ of
\begin{equation}\label{switchend}
 \frac3{bs}+\frac{b+s}{b^2s^2}=1 .
\end{equation}

\begin{thm}\label{sep}
For $1/3\le q\le\tight$ the exact infimum over finite posets is
\[
 G(q)=
 \begin{cases}
  A(q),&1/3\le q\le\switch,\\
  B(q),&\switch\le q\le\tight.
 \end{cases}
\]
For $1/3<q\le\tight$ every pair satisfying $p(y,x)\le q$ has
$h_y-h_x>G(q)$. The infimum is unchanged if one restricts to width
two and to neighbors in order of mean rank.
\end{thm}

In particular $G(1/3)=2/3$. For $q=167/500$, the threshold in
Wu and Peng~\cite[Theorem~1]{wu}, one obtains
\[
 \frac{G(q)}2=\frac{221111}{666000}=0.3319984984\ldots .
\]
Section~\ref{errors} explains the relevance of the factor $1/2$.
Here $q$ is a bound on the probability of one specified order of the
pair. The endpoint $\tight$ gives no lower bound for $\delta(P)$.

\subsection{Rank differences}
Suppose that $x,y$ are incomparable and write
\[
 D=f(y)-f(x),\quad d=\EE D,\quad p=\PP(D<0),\quad
 g_i=\PP(D=i),\quad u=g_1=g_{-1}.
\]
The two adjacency counts agree by a swap. They are positive, since
incomparable points can occur consecutively in either order. For example,
place the union of their strict predecessor sets first, then the two
points, then the remaining points.

We use the Kahn--Saks inequalities~\cite{kahn}, in the form collected
by Brightwell, Felsner and Trotter~\cite[Lemma~2.1]{bft}. The sequences
$(g_i)_{i\ge1}$ and $(g_{-i})_{i\ge1}$ are log-concave with no internal
zeros. We also use
\begin{equation}\label{move}
 g_2+g_{-2}\le 2u,\qquad
 g_k\le g_{k-1}+g_{k+1}\quad(k\ge2).
\end{equation}
We recall the counting arguments for~\eqref{move}, including the second
inequality at $k=2$. See also Felsner and Trotter~\cite{ft} and Wu and
Peng~\cite[\S3]{wu}.

For the first inequality contract consecutive $x,y$ into a single
letter. Each contracted word admits both orientations. Count the moves
which swap one endpoint with its outside neighbor, increasing the
absolute distance to two. At either side there is at most one move
across the two orientations, except when the neighbor is incomparable
with both endpoints. In this case there are two. The occurrences of
such a neighbor on the left and on the right are equinumerous, by
sliding the contracted letter past it. Every word at absolute distance
two is reached at least once. Indeed its middle letter must be free to
cross at least one endpoint, by transitivity. It is reached twice
exactly when it can cross both. Each free left occurrence gives one
such word in each orientation, accounting for all the extra moves.
This proves the first inequality.

For the second inequality fix the letters outside $x,\ldots,y$ in a
word with $D=k$. The $k-1$ letters between them have a uniform relative
order among their linear extensions. Those above $x$ form an upset $U$
in the middle order. Those below $y$ form a downset $V$ disjoint from
$U$. The probability of membership in $U$ is nondecreasing with the
position. In fact, an adjacent pair in $U,U^c$ can always be exchanged,
giving an injection into the pairs in $U^c,U$. Therefore
\[
 \PP(\text{first in }U)+\PP(\text{last in }V)\le1 .
\]
On average at least one inward swap is possible. Count their inverses
from words at distance $k-1$. Each word contributes at most one, plus
one if both outward swaps are possible. In the latter case perform both
swaps. This injects these words into those at distance $k+1$, since the
two inward swaps recover the original. This proves~\eqref{move}.

Put $t=p/u\ge1$ and $r=1+1/t$. Log-concavity implies that the
ratios $g_{-i}/\PP(D\le-i)$ are nondecreasing on the support. Indeed,
the reciprocal is a sum of products of consecutive mass ratios, each
nonincreasing as the starting index increases. Hence
\[
 \PP(D\le-i)\le p(1-1/t)^{i-1},\quad
 \EE\posi{-D}\le pt,\quad g_{-2}\ge u(1-1/t).
\]
The expectation bound is strict when $t>1$, since $P$ is finite.
By~\eqref{move}, $g_2\le ur$. Positive log-concavity now gives
\[
 g_i\le ur^{i-1}\quad(i\ge1),\qquad
 \PP(D\le j)\le pr^j\quad(j\ge0).
\]
Consequently, for every integer $k\ge2$,
\begin{equation}\label{cost}
 \EE\posi{k-D}=\EE\posi{-D}+\sum_{j=0}^{k-1}\PP(D\le j)\le pt r^k .
\end{equation}
These geometric bounds underlie the packed sequences of
\cite[\S2]{bft}. For related mean-rank estimates see
\cite[\S6]{bai}, \cite[Appendix B]{prefix} and \cite[\S3]{wu}.

\begin{lemma}\label{ineq}
If $p\le q$, then for each $k\ge2$ the following are lower bounds for $d$:
\begin{align*}
 D_k(t)&=k-qt r^k,\\
 H_k(t)&=D_k(t)+\tfrac12\bigl(1-qr^{k-2}(1+2/t)\bigr).
\end{align*}
They are strict if $t>1$ or $p<q$.
\end{lemma}
\begin{proof}
Write $d=k-\EE\posi{k-D}+\EE\posi{D-k}$. Dropping the last term
gives $D_k$ by~\eqref{cost}. For $H_k$, use
\[
 1=\PP(D\le k-1)+g_k+\PP(D>k)
 \le pr^{k-1}+ur^{k-2}+2\EE\posi{D-k}.
\]
Here $g_k\le g_{k-1}+g_{k+1}$ and
$g_{k+1}\le\EE\posi{D-k}$. Substitution gives the stated bound.
\end{proof}

\section{Minimizing the lower bound}\label{minim}

We prove the lower bound in Theorem~\ref{sep}. Comparable points in the
specified direction have $d\ge1$, so assume incomparability. The functions
$D_k$ and $H_k$ are concave in $t>0$. This follows on expanding the
powers, since apart from the affine terms we subtract nonnegative
multiples of negative powers of $t$.

\subsection{The first three intervals}
For $1/3\le q\le0.36487$ the numbers in~\eqref{knots} satisfy
\[
 1\le a<1.16,\qquad 1.61<b<1.8,\qquad 2\le s<2.24 .
\]
They increase with $q$. On the intervals $[1,a]$, $[a,b]$ and $[b,s]$
use $D_2,H_2,D_3$, respectively. The values at the joins are
\[
 D_2(a)=H_2(a)=A(q),\qquad H_2(b)=D_3(b)=B(q).
\]
Since $D_2$ is decreasing on $[1,a]$, it remains to compare $D_3(s)$
with $B(q)$. The identity
\[
 F_3(s)-F_3(b)=(s-b)\left(1-\frac3{bs}-\frac{b+s}{b^2s^2}\right)
\]
does this. The expression in parentheses is strictly increasing in $q$.
It is negative at $0.36486$ and positive at $0.36487$, by substitution
of $b=2/(\sqrt{2/q-1}-1)$ and $s=4/(\sqrt{1+8/q}-3)$.
Thus~\eqref{switchend} has the asserted unique root and
$D_3(s)\ge B(q)$ for $q\le\tight$.

To compare the two remaining values, write
\[
 H_2(t)=\tfrac52(1-q)-q(t+2/t),\qquad
 A(q)-B(q)=q(b-a)\bigl(1-2/(ab)\bigr).
\]
The product $ab$ equals $2$ precisely when $b=(1-q)/q$.
Substitution into~\eqref{knots} gives the cubic defining $\switch$.
Its derivative is positive. We have therefore obtained
$d\ge\min\{A(q),B(q)\}$ on $[1,s]$, with the change at $\switch$.

\subsection{The other intervals}
Set $Q=36487/100000$. We check the remaining bounds at $Q$, using
$B(Q)<527/1000$. This suffices for comparison with $B(q)$ throughout
$[1/3,Q]$. Indeed $F_3$ is decreasing on $[1.61,1.8]$ and
$F_3(1.61)<7$, so
\[
 B'(q)=-F_3(b)-q F_3'(b)b'(q)>-7 .
\]
For each fixed $t$ the slope in $q$ of $D_k$ or $H_k$ with $k\ge4$
is less than $-7$, since
$t(1+1/t)^k\ge 4(4/3)^3$. The slope of $H_3$ is also less than $-7$,
since $F_3(t)\ge27/4$ and the added coefficient exceeds $1/2$.

The following entries are lower bounds at $Q$, multiplied by $1000$
and rounded down. Each follows by direct rational substitution. For
$H_3$ the left endpoint is $s$ at the actual $q$, where
$H_3(s)=D_3(s)\ge B(q)$ by the preceding calculation.
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Bound & Left & Right & Value at left & Value at right\\
\midrule
$H_3$ & $s$ & 2.72 & & 528\\
$D_4$ & 2.72 & 3.28 & 527 & 530\\
$H_4$ & 3.28 & 3.70 & 530 & 531\\
$D_5$ & 3.70 & 4.28 & 535 & 537\\
$H_5$ & 4.28 & 4.70 & 535 & 537\\
$D_6$ & 4.70 & 5.30 & 543 & 544\\
$H_6$ & 5.30 & 5.65 & 543 & 545\\
$D_7$ & 5.65 & 6.65 & 549 & 530\\
$D_8$ & 6.65 & 7.65 & 558 & 541\\
$D_9$ & 7.65 & 8.65 & 566 & 551\\
$D_{10}$ & 8.65 & 10 & 575 & 536\\
\bottomrule
\end{tabular}
\end{center}

For $t\ge10$ take $k=\lfloor t\rfloor+1$. The function
$t(1+1/t)^k$ is increasing on $[k-1,k]$. Hence $D_k(t)\ge D_k(k)$.
For $k\ge11$, using $\log(1+z)\le z-z^2/2+z^3/3$ at $z=1/k$, we have
\[
 (1+1/k)^k\le \frac{\ex}{1+c/k},\qquad c=\tfrac12-\tfrac1{33}.
\]
It follows that, at $Q$,
\[
 D_k(k)\ge k(1-Q\ex)+\frac{Q\ex c}{1+c/k}>0.533 .
\]
For the last inequality use $k\ge11$ and $\ex<2.719$ in
$k-Q\ex k/(1+c/k)$. This completes the lower bound by concavity.
If $q>1/3$, then $a>1$ and $D_2(1)>D_2(a)$. For $t>1$ strictness
follows from Lemma~\ref{ineq}.

\section{Two families of examples}\label{examples}

The orders differ by just one relation. Let $m,n$ be positive integers
and start with two chains
\[
 a_1<\cdots<a_m<x<z,\qquad
 b_1<\cdots<b_n<y .
\]
Add $b_n<x$ and take the transitive closure. In the second family
replace this extra relation by $b_{n-1}<x$ and $b_n<z$, omitting the
first of these when $n=1$. Equivalently, the second order is obtained
from the first by deleting the comparison $b_n<x$ alone.

Write
\[
 T=\binom{m+n}{m},\quad
 T_j=\binom{m+n-j}{n}\ (0\le j\le m),\quad
 t_n=1+\frac{m}{n+1},\qquad v_n=1+\frac{m}{n+2}.
\]
In either order, if $y$ comes before $x$ and $j$ of the $a_i$ come
after $y$, then $D=-(j+1)$. There are $T_j$ such extensions. Summing
by the hockey-stick identity once and twice gives
\[
 \sum_{j=0}^m T_j=Tt_n,\qquad
 \sum_{j=0}^m(j+1)T_j=Tt_nv_n .
\]
For the first family there are $T$ extensions of each positive
distance $1$ and $2$. Thus
\begin{equation}\label{firstfamily}
 p=\frac{t_n}{t_n+2},\qquad
 d=\frac{3-t_nv_n}{t_n+2}.
\end{equation}
For fixed $q>1/3$ choose $m=\lfloor (a-1)n\rfloor$ with $a$ as
in~\eqref{knots} and let $n$ increase. Then $p\le q$ and
$d\longrightarrow (3-a^2)/(a+2)=A(q)$. At $q=1/3$ use $F$.

In the second family the additional extensions have $x$ before $b_n$.
They end in $x b_n y z$ or $x b_n z y$, with
$\binom{m+n-1}{m}=T\rho_n$ choices for each, where $\rho_n=n/(m+n)$.
Their positive distances are $2$ and $3$. Hence
\begin{equation}\label{secondfamily}
 p=\frac{t_n}{t_n+2+2\rho_n},\qquad
 d=\frac{3+5\rho_n-t_nv_n}{t_n+2+2\rho_n}.
\end{equation}
Take $m=\lfloor (b-1)n\rfloor$. Since $t_n\le b$ and $\rho_n\ge1/b$,
we have $p\le q$ and
\[
 d\longrightarrow
 \frac{3+5/b-b^2}{b+2+2/b}
 =3-qb(1+1/b)^3=B(q).
\]

In the first family all points other than $x,y,z$ precede $x$.
In the second the only exception is $b_n$. It follows $x$ in
$2T\rho_n$ extensions, always immediately, and precedes it in more
extensions. Thus $h_{b_n}<h_x$. In both families $z$ precedes $y$
in fewer than half the extensions and then immediately precedes it,
so $h_z>h_y$. The lower bound gives $h_x<h_y$. In particular $x,y$
are neighbors. This proves Theorem~\ref{sep}.

\section{Errors in the mean ranks}\label{errors}

\begin{prop}\label{noisy}
Let $1/3\le q\le\tight$. Sort estimates $\widehat h_x$ satisfying
$|\widehat h_x-h_x|<G(q)/2$, breaking ties arbitrarily. For the resulting
list $\tau$,
\[
 M(P,\tau)\le q\quad\Longleftrightarrow\quad\delta(P)\le q.
\]
If $P$ is a nonchain and $M(P,\tau)\le q$, then every maximizing pair
lies in $\cT_\tau$. For $q>1/3$ the error bound may be inclusive.
\end{prop}
\begin{proof}
Comparable points have mean difference at least one, so $\tau$ is a
linear extension. By Theorem~\ref{sep}, every comparison of balance at
most $q$ is still oriented in the majority direction. Apply
Lemma~\ref{inside} as in Proposition~\ref{clip}.
\end{proof}

In particular the sharp conclusion off $\blk$ in Theorem~\ref{sharp}
holds for errors up to $G(\Lam)/2=0.30148413\ldots$ in each mean.
The number $G(q)/2$ is optimal for preserving the directions of
\emph{all} comparisons of balance at most $q$. For any larger error
allowance the examples of Section~\ref{examples} permit reversing the
two estimates. This does not imply optimality for detecting the existence
of a balanced pair.

Wu and Peng~\cite[Theorem~1]{wu} give $N(P,\sigma)>167/500$
outside $\blk$ in arbitrary width, for every ordering $\sigma$ by
the true means. To apply their theorem, suppose that along a
list $\tau$ no step goes down by $G(q)$ or more in true mean.
If $N(P,\tau)\le q$, then every step is strictly increasing in true
mean by Theorem~\ref{sep}. Thus any lower bound $N(P,\sigma)>q$
valid for all exact mean lists on a class of posets holds also for
these approximate lists. In particular, applying this implication to
the $167/500$ result stated by Wu and Peng~\cite{wu} gives the tolerance
$221111/666000$ in place of $0.3315$, with equality allowed by the
strict part of Theorem~\ref{sep}. This is the only application of their neighbor theorem here.

\section{Scope of the formal proofs}\label{scope}

The insertion proof in Lean starts with the majority order, so its
local counting statements do not depend on estimates for the means.
It proves the three-start calculation, the insertion counts,
the rank drop and Theorem~\ref{antichain}. For Theorem~\ref{main} on
general posets the formal proof is a reduction. Its inputs are the
early estimates and opening condition, log-concavity of rank counts,
and the integer tests in Section~\ref{scores}. The rank estimates are
specified in Section~\ref{early}. We need the structural input only when there are
distinct minima $x,y$ with $p(y,x)\le1/3$ and $y$ belongs to a
three-element antichain. In this case the first two majority labels
must be the only minima and at most one point may have the first
as its sole strict predecessor. The integer tests are checked separately on
the rows exported from Lean.

The formal proof of Theorem~\ref{minimal} includes necessity and the
examples attaining the bound. For Theorem~\ref{sharp} it proves the
optimal constant using Ye's formalization~\cite{ye} and
Proposition~\ref{transfer}. The assertion on all maximizing pairs is
formalized for $N\le7/20$. The larger finite-size threshold is proved
in Proposition~\ref{clip} by the projection argument.

For Theorem~\ref{sep} the scalar minimization through $\switch$ is
formalized assuming the inequalities of Lemma~\ref{ineq}. The
probabilistic derivation, the second branch and the limiting examples
are given in the text.

\appendix
\section{The case of several children at equality}\label{endpoint}

We finish the proof of Proposition~\ref{opening}. A child will mean a point
with mask $1$. Write $d$ for the number of children and $b_0$ for the
number of points with mask $2$ or $3$. Suppose $d\ge2$.
We use the reductions and finite insertion inequalities of
\cite[\S\S2--13]{prefix}, with the changes below. All section and
equation numbers preceded by H refer to the version of~\HH{} with
Appendices A and B.

In H the strict inequality $\delta(P)<1/3$ forces $d\ge2$ since
otherwise the probabilities of the three starts in Section~\ref{runs}
would sum to less than one. Here $d\ge2$ is the case under consideration.
In what follows an inversion has probability at most $1/3$ and the
opposite order has probability at least $2/3$. These bounds suffice
whenever the contradiction is a strictly positive sum of scores whose
expectations are nonpositive. We give the details needed to retain the
bounds supplying those scores.

\subsection{The fourth and fifth labels}
Use the opening lemma of H~\S2 with its multiplicity hypothesis.
Write $q=\PP(2\pre1)\le1/3$. Until $1$ appears, its chance of being
next is at least $1-q$ by Lemma~\ref{deletion}, so $h_1\le1.5$.
For $d_4=3,7$ we have $2h_2\le h_4$. For $d_4=5,7$ we have
$2h_3-h_1\le h_4$ and
\[
  1.0735h_2\le0.9265h_3+0.0735h_1-0.387
\]
by H, Proposition A.7.1. Thus the bound $h_2\le2.9$ used in these
cases holds with the weak hypotheses.

For clarity, let $m\ge9$ be a late child, $u=m-1$ and $z=m+1$.
In H~\S\S2.2--2.3 the lower bound on $h_m-h_u$ uses
$\PP(m\pre u)\le1/3$ and $\PP(u\pre1)\le q^2$. The latter event
requires two choices avoiding $1$. The upper bound from the other
side uses $\PP(m\pre z)\ge2/3$ and $\PP(1\pre z)\ge1-q^2$.
In particular the packing of the positive distances uses mass at least
$2/3-\PP(u\pre1)$, and the negative first moment is bounded using
$\PP(m\pre u)^2\le1/9$. The comparison with a constant part followed
by a geometric tail in H~\S2.2 is monotone up to and including $1/3$.

There is one more endpoint in H~\S2.4. Put $\mu=e(P)/e(P-m)$ and
$\alpha=r_{P-m}(1)$. The insertion inequality there gives
\[
 \frac1{1-q}\ge\frac1\alpha-\frac1{\alpha(1-q)\mu},
 \qquad \alpha\ge1-q-1/\mu\ge2/3-1/\mu .
\]
This weak lower bound is exactly what is substituted in the tests.
The bound $1/\mu\le1/(h_m-h_1)<1/3$ follows from the second moment
estimate of H~\S2.1 and $m\ge9$. Once $m\le18$ is obtained by the
rational comparisons, the probability of starting with $1,m$ is at least
\[
 \frac1\mu\left(\frac23-\frac1\mu\right)
 \ \ge\ \frac{2/3}{18+1.967}
       \left(\frac23-\frac{2/3}{18+1.967}\right)>0.021.
\]
Thus the strict margin in H~(4) comes from the constants. The same
bounds with $h_2\le3.4$ apply to the late third child in H~\S\S4, 10.1.
For $d_5=2,3$ this follows from $2h_2\le h_5$, and for $d_5=5,7$
from $2h_3-h_1\le h_5$ and the displayed gap at $2,3$.

The tests of H~\S\S2.4--2.7 now use the same closed ranges for every
parameter. The $530$ comparisons for H~(5) have slack exceeding $0.00042$.
The $2\,515$ insertion rows exclude fourth masks $2,3,5,7$
and, when $d_4=1$, fifth masks $1,9,11,13,15$. We are left with
\begin{equation}\label{fourth}
 (d_1,d_2,d_3,d_4)=(0,0,1,1),\qquad d_5\in\{2,3,5,7\}.
\end{equation}

\subsection{Bounds when neither mask 2 nor mask 3 occurs}\label{no23}
Assume $b_0=0$. Every point other than $1,2$ is a child or lies above
a child. In particular only $2$ can precede $1$, so $h_1\le4/3$.
We first give the version of H~(7) needed at equality.

Let $y$ have greatest predecessor $z$, let $x<y$ be incomparable with
$y$ and above $z$, and let $v>y$ be above $z$. Put
\[
 H=h_x-h_z,\quad W=h_y-h_z,\quad C=h_v-h_z,\quad
 \mu=e(P)/e(P-y).
\]
Here $H$ and $C$ are local to this estimate. In the exponential
representation of H~\S5.2 on $P-y$, write $D'$ for the time from $z$
to $x$ and $A$ for the time from $z$ to the first successor of $y$.
The ceiling is used if necessary. Write $\EE_0,\PP_0$ for this law and
put $\alpha=\PP_0(D'<A)>0$, $p=\PP(y\pre x)$.
The residual time inequalities of H~\S5.2 give
\[
 H\le p(\mu+\EE_0 D'),\qquad
 \alpha\EE_0 D'\le p\mu .
\]
Here is the conditioning argument. Use the exponential coordinates
described in Appendix~\ref{gapapp}, with $z$ fixed at zero. Given $A,D'>s$,
translate by $-s$. The coordinate of $z$ is now $-s$ and the coordinates
of $x$ and all successors of $y$ are positive. Increasing the fixed
coordinate of $z$ to zero can only increase the means of increasing
functions of the other coordinates. Indeed, allow the two values $-s,0$
for this coordinate with counting measure and apply FKG~\cite{fkg}, as
in H~\S2.1. At zero the added positivity restrictions hold automatically.
Thus the conditional mean of $A+D'-2s$ is at most $\mu+\EE_0 D'$.
Integrate in $s$, using
\[
 \int_0^{\min(A,D')}(A+D'-2s)\,ds=AD',\quad
 \EE_0\min(A,D')=p\mu,\quad \EE_0(AD')=\mu H .
\]
This proves the first inequality. Under the same conditioning, the
decreasing event $A\le s+\varepsilon$ can only reduce the mean of $D'-s$.
Integrate $(D'-s)\ind_{\{D'>s,\ s<A\le s+\varepsilon\}}$ over $s\ge0$,
divide by $\varepsilon$ and let $\varepsilon$ decrease to zero.
The integral after division is bounded by $D'$, and its limit is
$(D'-A)_+$. The corresponding integral of the indicator alone tends
to $\ind_{\{D'>A\}}$ almost surely. We get
$\EE_0(D'-A)_+\le(1-\alpha)\EE_0 D'$, proving the second inequality.

The mass at distance one in either direction is $\alpha/\mu$.
Each positive distance $f(y)-f(x)$ has mass at most this, by moving $y$
to just after $x$. Filling the shortest distances first bounds the positive
contribution from below. On the other side the conditional probability of
stopping at the next distance is nondecreasing by the Kahn--Saks
inequality~\cite[Theorem 2.5]{kahn}, as for the tails in
Section~\ref{scores}. Thus
\[
 W-H\ge\frac{1-p}{2}
       +\left(\frac{(1-p)^2}{2}-p^2\right)\frac\mu\alpha
       \ge\frac13+\frac\mu{9\alpha},\qquad
 H\le\frac\mu3+\frac\mu{9\alpha}\le\frac{4\mu}{9\alpha}.
\]
In particular
\begin{equation}\label{twoH}
 5H+4/3\le4W,\qquad 2H\le W-1/3+\mu/3 .
\end{equation}
The first inequality needs no $v$.

For the other side put $p'=\PP(v\pre y)\le1/3$. The moment bounds of
H~\S5.2 yield $C\ge(1-p')\mu$ and, with $\lambda=1.6$,
\begin{equation}\label{rightH}
 W\le\frac{1+p'}2 C+
 \frac{p'}{\log\lambda}\bigl(C-(1-p'\lambda)\mu\bigr).
\end{equation}
Indeed, for the time $B'$ from $z$ to $v$ put $R=(A-B')_+$.
Then $\EE_0R=p'\mu$. For $p'>0$ write $r=1/\PP_0(R>0)$.
The tangent bound for the log-concave survival function of $A-B'$
and the second moment bound conditional on $R>0$ in H~\S5.2
use Pr\'ekopa's theorem~\cite{prekopa}. They give
\[
 C\ge\mu(1-p'\lambda+p'r\log\lambda),\qquad
 2\mu W\le(1+p')C\mu+2r(p'\mu)^2 .
\]
Eliminating $r$ proves~\eqref{rightH}. If $p'=0$, then $A\le B'$
almost surely, giving $2W\le C$ directly.

The right side of~\eqref{rightH} is nondecreasing as $p'$ is raised to
$1/3$, since $C\ge(1-p')\mu$. With $\mu\le3C/2$ and~\eqref{twoH}
we obtain
\[
 H\le\left(\frac7{12}+\frac{0.05}{\log1.6}\right)C-\frac16
   <0.690C-\frac16 .
\]
The last strict sign follows from $\log1.6>0.4700$, for instance by
the first four terms of the series for $2\operatorname{arctanh}(3/13)$.

Take $z=1$, $y=m$ a child with $m\ge4$, $x=m-1$ and $v=m+1$.
Using the looser displacement bound $1.794$ of H~\S5 gives
\[
 m-2.794\le h_{m-1}
 \le0.690(m+2.794)+0.310(4/3)-1/6<0.691m+2.180 .
\]
It follows that $m\le16$, $\mu\le1.5(16+1.794)=26.691$ and,
on subtracting $0.666(m-1-i)$, that $h_i\le3.250+0.667i$ for $i<m$.
The exceptional score for the word $(0,0,1,1,7,7,11,23,23)$ uses
$5h_8-4h_9-h_5+4/3\le0$ by~\eqref{twoH}, with $z=5$.

For a child $m$ beyond a prefix of at least three labels, let
$\xi=r_{P-[2]}(m)$ and $N=1+H_{P-[2]}(\{i:2<_{P}i\})$.
By counting slots for $2$ after prepending $1$, H~(6) gives
\[
 N\le2h_2-1,\qquad N/\mu\ge\xi(3-\xi),\qquad
 \PP(\text{start }1,m)=1/\mu-\xi/N.
\]
Here the first point after deleting $[2]$ is a child. If it is $m$,
the other children have combined probability at least $1-\xi$ at the
next step. This proves the middle bound by counting slots which keep
$1,m$ adjacent. For $\xi\le0.4$ the start probability is at least
$(8/13)/26.691>0.023$. Otherwise $N/\mu\ge2\xi$ gives a lower bound
$0.4/(2h_2-1)>0.023$, since $h_2\le3.794$.

\subsection{Two children in this case}\label{case3}
We still assume $b_0=0$ and now $d=2$. We derive the two prefix
comparisons and the two bounds on first probabilities used in H~\S5.3.
All run lengths in this subsection refer to a uniform extension of
$S=P\setminus[4]$. Let $U,V,L$ count entries before the first successor
of $4,3,2$, respectively, with means $u,v,\ell$. Every point of $S$ lies
above $3$ or $4$, so $UV=0$. Let
$\alpha=\PP_S(U>0)$ and $\beta=\PP_S(V>0)$.

Until the $U$ run ends, all original minima which would stop it remain.
Its continuation probability is at most $\alpha$ by
Lemma~\ref{deletion}, and likewise for $V$. Thus
\[
  \alpha\ge\frac{u}{1+u},\qquad \beta\ge\frac{v}{1+v},\qquad uv<1.
\]
For the last inequality, if $uv>0$ both geometric bounds are strict by
finiteness, and $\alpha+\beta\le1$. If $uv=0$ there is nothing to prove.

For a fixed list let $F_0$ count its extensions to $P$, $G$ those with
$3\pre2$, and $K$ those with $4\pre3$. Put $A=\min(U,L)$ and $B=\min(V,L)$.
Begin with $3$ and insert $4$ after $j$ entries of $S$ for $0\le j\le U$,
or begin with $4$ and insert $3$ for $0\le j\le V$. Prepend $1$.
With $T=L+2+\ind_{\{j\le L\}}$ there are $T+1$ slots for $2$, of
which $T-1$ in the first case and $(T-j-2)_+$ in the second count for
$G$. Only the second case counts for $K$. Summing gives
\begin{align*}
 F_0&=8+3(U+V)+2L+(U+V)L+A+B,\\
 G&=3+U+2L+UL+A+BL-B(B-1)/2,\\
 K&=4+3V+L+VL+B .
\end{align*}
Both $3K-F_0$ and $3G-F_0$ have nonpositive expectation. Now
\[
 3K-F_0+\tfrac12(3G-F_0)=
 \tfrac92+\tfrac92V+3L-3U+
 \tfrac32\bigl(VL+B+BL-B(B-1)/2\bigr).
\]
The bracket is nonnegative, so $u\ge3/2+3v/2+\ell$. Also
\[
 3G-F_0=1-3V+4L+2UL+2A+J,\quad
 J=-VL+3BL-\tfrac32B(B-1)-B.
\]
If $V<L$ then $J\ge0$. If $V\ge L$ then
$J=L(L+1)/2-L(V-L)$. On $V>L$ expose the first $L+1$ entries.
By Lemma~\ref{deletion} the expected remaining length of the $V$ run is
at most $v$. Since $L(L+1)/2\ge L$, this gives $\EE_S J\ge-\ell v$.
It follows that
\[
 (3+\ell)v\ge1+4\ell,\qquad v\ge1/3,\qquad u\ge2.
\]
Hence $v<1/2$ by $uv<1$, and the first inequality gives $\ell<1/7$.

We can now show $\EE_S J\ge0$. The original minima counted by $\alpha$
which are above $2$ have combined first probability at least
$\alpha-\ell\ge2/3-\ell$. Each stops the $V$ run. On $V\ge L$ fix the
first $L$ entries, which avoid successors of both $2$ and $3$.
If there is another entry, condition on its being above $2$, as required
by the definition of $L$. All the indicated minima remain. Their combined
probability cannot decrease under the deletion or under this conditioning.
If the next entry continues the $V$ run, its expected remaining length
after that entry is at most $v$. Accordingly the conditional mean of
$V-L$ is at most
\[
 (1-2/3+1/7)(1+1/2)<1 .
\]
When the list ends at $L$ the difference is zero. This proves the
claim about $J$. We obtain
\[
 3v\ge1+4\ell,\qquad u\ge2+3\ell,\qquad \ell<1/12,
\]
where the last assertion follows by multiplying the two lower bounds
and using $uv<1$.

For an ideal of mask $j$ write $W_j$ for the probability of any one
specified linear extension of that ideal as an initial list. Inserting a
single point gives
\[
 (W_7,W_{11},W_{13})=W_{15}(1+u,1+v,1+\ell).
\]
In particular $3W_{13}\le W_7$ and $4W_{13}\le3W_{11}$, as in H~(8).
The minima of $S$ which are not above $3$ have masks $9$ and $11$.
Their combined mass is $\beta\ge(1+4\ell)/(4+4\ell)\ge1/4$.
Those of mask $9$ have mass at most $\ell$, since they are not above
$2$. Hence the mass of mask $11$ alone is at least
\[
 (1+4\ell)/(4+4\ell)-\ell\ge35/156>0.223.
\]
After a prefix avoiding the group in question all its minima remain
available. This is precisely the first probability bound used in H~(10).
Together with Section~\ref{no23} these inequalities give all the extra
terms in the scores of H~\S\S5.4--5.6. In particular those scores are
valid even when one or both inversion inequalities are equalities.

\subsection{The initial means for two children}\label{box}
In this subsection assume $d=2$, allowing any $b_0$. Write
$r=\PP(f(1)=1)$, and let $u,v,w$ be the first probabilities of $2,3,4$
after deleting $1$. Write $v',w'$ for those of $3,4$ after deleting
$1,2$ and put $e=1-v'-w'$. Let $s$ be the first probability of $4$
after deleting $1,3$, and $t$ that of $3$ after deleting $1,4$.
These variables are local to the present calculation.
By deletion and interchange of two adjacent incomparable points,
\[
 \begin{gathered}
 u+v+w=1,\qquad r\ge2/3,\qquad 1-r\le u\le(1-r)/r,\\
 v'\ge v,\qquad w'\ge w,\qquad s\ge w,\qquad t\ge v,\qquad vs=wt .
 \end{gathered}
\]
After $14$ the probability of $2$ is $uw'/w$, so the mass of mask $9$
at this stage is $k_4=1-uw'/w-t\ge0$. After $13$ the corresponding
mass of mask $5$ is $k_3=1-uv'/v-s$.

Here are the weak forms of H~(12) and (13),
\begin{align}
 rw+(1-r+ru+2rue)w'&\le1/3,\label{fourbefore}\\
 rv[1+s(1+k_4)]&\le1/3.\label{threebefore}
\end{align}
For~\eqref{fourbefore}, count $4$ before $3$ on $14$, $124$, on
lists starting with $2$ in which $4$ immediately follows $1$, and on
$12i4$ or $21i4$ with $d_i=2,3$. These classes are disjoint. In the
last three classes use the lower bound $w'$ just before $4$ is chosen.
For~\eqref{threebefore} count $3$ before $2$ on $13$, $143$ and $14i3$
with $d_i=9$, using the lower bound $t$ after $14i$.

As $w'\ge w$, we have $(1+ru)w\le1/3$ and hence $w<1/3$.
If $r\ge3/4$, then $u\le1/3$ and
\[
 rv(1+w)=r(1-u-w)(1+w)>
 \tfrac34(1-\tfrac13-\tfrac13)(1+\tfrac13)=\tfrac13,
\]
contrary to~\eqref{threebefore}. Thus the closed box of H~\S7 is valid,
\[
 2/3\le r\le3/4,\qquad 1/4\le u\le1/2,\qquad 0\le w\le1/3.
\]
The further lower bound on the left of~\eqref{threebefore} is
$rv[1+w(1+u+w)-uw']$. Indeed, substitute $vs=wt$ and minimize
$t(2-uw'/w-t)$ on $[v,1-uw'/w]$ at $v$.

For completeness, after $2$ the chance of $1$ is $ru/(1-r)$.
Other available points remain after $21$, so $e\ge1-ru/(1-r)$.
If $g$ bounds the first mass of mask $7$ from below after deleting $[3]$,
then $e+w'+k_3+g\le1$ by deletion. This gives
$v'\ge v(1+g-s)/(1-w)$. For $d_i=7$ the first probability of $i$ after
deleting $[3]$ is at least $(2(i+1.794)-5)^{-1}$. In fact its mean
first successor rank there is at most $2h_i-M_i-1$ by conditioning on
the first entry and deleting the rest of $[3]$. Now use~\eqref{slots},
\eqref{jensen} and $M_i\ge3$. At $i=5,6$ this supplies $0.116,0.094$.

Once a minimum is available its expected remaining rank is at most the
reciprocal of its current first probability. Conditioning on the first
entry for $1$ and on the first two for $2$ therefore gives
\[
 h_1\le1+\frac{(1-r)^2}{ru},\qquad
 h_2\le1+r\left(1+\frac{v^2/v'+w^2/w'}u\right).
\]
The rational interval calculation \texttt{bounds.py} of~\cite{repo}
uses the weak inequalities above. It rejects a box on a comparison only
when the lower bound exceeds the permitted upper bound. Its strict upper
bounds on the two means are as follows, with
$M_{12}=\EE\max(f(1),f(2))=h_1+h_2-1$.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Additional condition & $g$ & $h_2$ & $M_{12}$ & Boxes\\
\midrule
None & 0 & 2.95 & 3.36 & 345\\
$d_5=7$ & 0.116 & 2.80 & 3.20 & 1951\\
$d_5=d_6=7$ & 0.210 & 2.75 & 3.15 & 1657\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Exhaustion of the cases}\label{endcases}
We specify how the preceding estimates enter the remaining calculations
of~\HH. The insertion tests there fix the exterior order and sort the
named points by the last slots in which they can be placed. The number
of slots between consecutive deadlines may be any nonnegative integer.
For instance, assigning a fixed string of $r$ points to $z$ slots in
weakly increasing order gives $\binom{z+r-1}{r}$ possibilities for
$z>0$. For $z=0$ only the empty string is possible. Summing the score
over these placements gives the polynomials of H~\S\S2.7 and 6.
The tests in~\cite{repo} certify strict positivity of the conditional
sum over the permitted orders and slot counts. All inequalities on the
other side of this comparison can therefore be weak.

For the later labels H~\S8 uses $p(y,x)\le1/3$ for an earlier
incomparable $x$ and later $y$, explicitly including equality.
The rank estimates for a delayed mask in H~\S\S8--13 use this bound,
the displacement and gaps of H~\S3, and the caps in
Section~\ref{box}. In the third row of H~\S10.3, the bound for a
point of mask $7$ follows from
\[
  \EE\min(f(2),f(3))\ge2-\PP(f(2)=1)\ge5/3,\qquad
  \EE\max(f(2),f(3))\le h_2+h_3-5/3 .
\]
Indeed $1<_{P}3$. Only the upper bound in this display enters the
rank comparison. The prefix probabilities used for marks are lower
bounds. A lower bound $\eta$ on $\PP(E)$ gives the score
$\eta-\ind_E$ even when $\PP(E)=\eta$.

We now follow the alternatives in~\eqref{fourth}.
\begin{enumerate}
\setlength{\itemsep}{3pt}
\item If $b_0=0$, H~\S5 uses the estimates just proved in
Sections~\ref{no23} and~\ref{case3}. The first enumeration gives respectively
$2,7,11,9,0$ surviving prefixes at lengths $5$ through $9$, after setting
aside $(0,0,1,1,7,7,23)$ with $d=2$. The continuation from this word
gives $9,21,3,0$ survivors at lengths $8$ through $11$. This covers
every possible number of children.
\item For $d_5=2,3,5$, the enumeration of H~\S10 leaves respectively
$19,62,57$ words of length eight. Each has two children so far. The
late-child bounds of H~\S10.1 exclude a third in all $138$ cases.
H~\S\S10.2--10.3 settle masks $2,3$ with the exception of
\[
   (0,0,1,1,3,7,15,31,j),\qquad j\in\{39,47,55,63\}.
\]
These four words are treated in H~\S12. Mask $5$ is treated in H~\S11.
\item For $d_5=7$, H~\S4 excludes a third child. We have $d=2$ and
$b_0>0$ by the first case. Until a mask $2$ or $3$ has occurred, its
later occurrence is therefore guaranteed. This is the existence
hypothesis in H~\S13. The enumeration there sends $35$ words of length
nine to H~\S9 and eight to H~\S12, accounting for the twelve words
there with the four above. The other branches close in H~\S13.
\end{enumerate}
The $18\,453$ rows in the main calculation of~\cite{repo} are distributed
as follows. They are separate from the rows in Section~\ref{scores}.
\begin{center}
\begin{tabular}{@{}llr@{\qquad}llr@{}}
\toprule
Directory & H, sections & Rows & Directory & H, sections & Rows\\
\midrule
\texttt{opening} & 2, 10 & 7193 & \texttt{third} & 4 & 972\\
\texttt{bzero} & 5 & 1326 & \texttt{five} & 11 & 1319\\
\texttt{twelve} & 12 & 148 & \texttt{early} & 9 & 275\\
\texttt{insert} & 13 & 3579 & \texttt{seven} & 13 & 3641\\
\bottomrule
\end{tabular}
\end{center}
Thus every branch under $d\ge2$ leads to a positive conditional sum
for a score with nonpositive mean. This contradiction proves
Proposition~\ref{opening}.\hfill$\square$

\section{The gap before a delayed point}\label{gapapp}

We give a proof of~\eqref{del}, the inequality of H~\S8.1. In the case
where $x$ occurs before the last predecessor of $y$, we integrate over
the possible insertion times of $y$. This avoids conditioning on an exact
value of the last predecessor time.

Put $p=\PP(y\pre x)$, $a_0=\PP(f(y)=f(x)+1)$ and $m=1-p-B$.
Incomparability permits $x,y$ to be adjacent in either order, so $a_0>0$.
Let $Q=P-y$ and $\mu=e(P)/e(Q)$. Give the points times $Z_i$ between
zero and a variable ceiling $s$ in accordance with their order, with
density proportional to $e^{-s}$. Each linear extension has integral
one, since changing to the successive spacings, including the two end
spacings, gives independent mean-one exponentials. In particular the
expected time difference on any event defined by the order equals the
corresponding expected rank difference on that event.

Translate the times by $-Z_x$, retaining both the floor and the ceiling.
In $Q$ denote the latest predecessor time for $y$ by $U$ and its first
successor time by $L$, using the ceiling if needed. Put $V=L-U$.
Integrating the coordinate of $y$ over $(U,L)$ gives $\EE_Q V=\mu$.
For any function of the other times, expectation in $P$ is expectation
in $Q$ weighted by $V/\mu$. Write $C_0=\{U<0<L\}$. Inserting $y$ just
after $x$ gives $\PP_Q(C_0)=a_0\mu$, and integration on $(0,L)$ gives
\[
 c:=\EE_Q[L\mid C_0]=m/a_0.
\]
The translated density is proportional to the exponential of the floor
minus the ceiling. The constraints are order inequalities. Thus the
FKG inequality~\cite{fkg} applies also after fixing coordinate bounds,
as in H~\S2.1. Indeed, the feasible region is closed under coordinatewise
minimum and maximum, and the density is log-modular there. One can
first restrict to a bounded grid and then pass to the integral.

\subsection{The positive distances}
For each integer $j\ge1$ we have
$\PP_P(C_0,\ f(y)-f(x)=j)\le a_0$. Indeed, all predecessors of $y$
occur before $x$, so moving $y$ immediately after $x$ is legal and,
for fixed $j$, injective. The mass $m$ therefore
contributes at least $m^2/(2a_0)+m/2$ to $h_y-h_x$. One way to see the
bound is to spread each atom uniformly over its centred unit interval
and fill from $1/2$ at density $a_0$.

For $s>0$ impose $U\le s<L$ in $Q$. This amounts to coordinate bounds
on all predecessors and successors. Both $L$ and $\ind_{\{U>0\}}$ are
increasing. If $0<U\le s<L$ has positive probability, the mean of $L$
there is at least its mean on $U<0,\ L>s$. The latter mean is at least
$c$, since $L>s$ truncates $L$ from below on $C_0$. Thus in all cases
\[
 \EE_Q[(L-c)\ind_{\{0<U\le s<L\}}]\ge0 .
\]
Integrate in $s$ to get
$\EE_Q[(L-c)V\ind_{\{U>0\}}]\ge0$. On $U>0$ the mean time of
$y$ relative to $x$, given all other coordinates, is $(L+U)/2$. The contribution from this
event to $h_y-h_x$ is consequently at least $(c+1)B/2$, since
$\EE_P[U\ind_{\{U>0\}}]\ge B$ by the integer rank difference.

The negative distances have total mass $p$ and first mass $a_0$ by
interchange. Their absolute first moment is at most $p^2/a_0$ by
Kahn--Saks log-concavity~\cite[Theorem 2.5]{kahn}. Indeed the conditional
hazard starts at $a_0/p$ and never decreases. Adding the contributions,
\begin{equation}\label{gappr}
 h_y-h_x\ge\frac{(1-p)m/2-p^2}{a_0}+\frac{1-p}{2}
 \ge \frac{1/9-B/3}{a_0}+\frac13 .
\end{equation}

\subsection{Eliminating the adjacency probability}
Let $R=\min\{(-U)_+,V\}$, the length available for $y$ before $x$.
Then $\EE_Q R=p\mu$. On $C_0$, $-U$ is decreasing and $L$ is
increasing. Hence by FKG,
\[
 \frac1\mu\EE_Q[(-U)L\ind_{C_0}]
 \le m\,\EE_Q[-U\mid C_0]\le mp/a_0,
\]
where the last step uses $R=-U$ on $C_0$. This bounds the contribution
to $h_x-M_y$ when the last predecessor is before $x$ and $x$ is before
$y$.

On $y\pre x$ split the distance from the last predecessor to $x$ at $y$.
The part from $y$ to $x$ contributes at most $p^2/a_0$ as above. The
first part contributes $\EE_Q R^2/(2\mu)$ by integration. Conditional on
$U<0$, the survival function $S(t)$ of $R$ is log-concave by
Pr\'ekopa's theorem~\cite{prekopa}, since $U<-t$ and $L-U>t$ are
systems of linear inequalities in the times and $t$. As $S(0)=1$,
$S(r+t)\le S(r)S(t)$ for $r,t\ge0$. Integrating over the quadrant gives
\[
 \frac{\EE_Q R^2}{2\mu}\le
 \frac{p^2\mu}{\PP_Q(U<0)}\le \frac{p^2}{a_0}.
\]
On $U>0$ the contribution to $h_x-M_y$ is at most $-B$. It follows that
\[
 h_x-M_y+B\le \frac{mp+2p^2}{a_0}
       \le\frac{4/9-B/3}{a_0}.
\]
Combine this with~\eqref{gappr}, using $B\le1/3$, to obtain
\eqref{del}.\hfill$\square$

\par\bigskip
\noindent\textbf{Use of AI tools.} The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.3 Astra. The author is responsible for the content.

\end{document}